\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Large girth and uniquely restricted matchings in bipartite graphs},
  pdfauthor={Youcheng Wang},pdfsubject={Extremal and algorithmic graph theory},
  pdfkeywords={uniquely restricted matching, bipartite graph, girth,
  bi-hole, derandomization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ur}{\nu_{\mathrm{ur}}}
\newcommand{\triz}{\operatorname{tri}_0}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Cfree}{$C_4$-free}
\begin{document}
\begin{center}
{\LARGE\bfseries Large girth and uniquely restricted matchings\\[4pt]
 in bipartite graphs\par}
\medskip
{\large Youcheng Wang\par}
\end{center}

\begin{abstract}
A matching is uniquely restricted if no other matching covers exactly the same
vertices. Write $\ur$ and $\nu$ for the maximum sizes of a uniquely restricted
matching and an ordinary matching, respectively. We disprove Conjecture~1.4 of
the 2018 preprint of F\"urst and Rautenbach. For every positive integer $g$,
there is a connected cubic bipartite graph of girth at least $g$ with
$\ur<0.9182\,\nu$. We derive this from earlier results on triangular
submatrices, empty rectangles and short cycles, and give a self-contained
proof using independent permutations and edge switches.
For bipartite graphs of maximum degree $d$ without four-cycles, we give a
deterministic polynomial-time algorithm that finds a uniquely restricted matching
of size at least $(2\ln d-4\ln\ln d-O(1))\nu/d$. It selects private neighbors
twice, reversing the roles of the two parts on the second pass. A reciprocal
moment estimate handles the dependence caused by six-cycles, even when degrees
vary. Conversely, for every $C>2+\sqrt2$ and all sufficiently large $d$,
connected $d$-regular bipartite graphs of arbitrarily large girth can satisfy
$\ur\le C(\ln d)\nu/d$.
\end{abstract}

{\small\noindent\textbf{Keywords.} Uniquely restricted matching, bipartite graph, girth,
bi-hole, \mbox{derandomization}.\par}

\section{Introduction}\label{sec:intro}

Graphs are finite, undirected and simple unless we explicitly allow parallel
edges. A matching $M$ in $G$ is \emph{uniquely restricted} if it is the only
matching covering exactly the vertex set $V(M)$ \cite{ghl}. Equivalently,
$G[V(M)]$ has a unique perfect matching. A cycle alternating between edges
in and outside $M$ would give a second such matching by exchange. Conversely,
the symmetric difference of two distinct perfect matchings contains an
alternating cycle.

Let $\ur(G)$ denote the maximum size of a uniquely restricted matching and
$\nu(G)$ the matching number. The two are equal in every forest. If all cycles
are long, how close must these numbers be? F\"urst and Rautenbach
\cite[p.~3, Conjecture~1.4]{frpre} conjectured that for every $\epsilon>0$
and every positive integer $\Delta$ there is a positive integer
$g=g(\epsilon,\Delta)$ such that
\[
     \ur(G)\ge (1-\epsilon)\nu(G)
     \quad\text{whenever }\Delta(G)\le\Delta
     \text{ and }\operatorname{girth}(G)\ge g.
\]
Here and below, the conjecture number refers to version~2 of their 2018
preprint. The journal article appeared under a different title \cite{frpub}.

\begin{theorem}\label{th:cubic}
For every positive integer $g$ there is a connected simple cubic bipartite
graph $G$ of girth at least $g$ such that $\ur(G)<0.9182\,\nu(G)$.
\end{theorem}

Thus $\Delta=3$ and $\epsilon=0.0818$ refute the conjecture. This is
consistent with the lower bound $(|V(G)|-1)/3$ for connected subcubic
graphs of girth at least seven \cite{fhr}, extended to girth at least five
with two exceptions \cite{frshort}. In a cubic bipartite graph on $2n$
vertices, $\nu(G)=n$, so that bound gives a ratio tending to $2/3$.

Our algorithmic result uses only the exclusion of four-cycles. All logarithms
are natural. We write $d$ for the actual maximum degree in the algorithm.

\begin{theorem}\label{th:algo}
There is a deterministic polynomial-time algorithm that, given a \Cfree{}
bipartite graph $G$ of maximum degree $d$, returns a uniquely restricted
matching of size at least
\[
         \frac{2\ln d-4\ln\ln d-O(1)}{d}\,\nu(G)
          \qquad(d\longrightarrow\infty).
\]
Proposition~\ref{prop:finite} gives a rational guarantee for every $d\ge1$.
\end{theorem}

Starting from a maximum matching, the algorithm sets aside edges incident
with low-degree vertices. On the remaining graph it builds two induced
matchings in an order that rules out alternating cycles. By using vertices
missed in the first pass, the second pass contributes almost as many edges
to the lower bound as the first. This accounts for the coefficient $2$.

\begin{theorem}\label{th:upper}
For every real $C>2+\sqrt2$ there is an integer $d_0(C)$ such that for every
integer $d\ge d_0(C)$ and every positive integer $g$ there is a connected
simple $d$-regular bipartite graph $G$ of girth at least $g$ satisfying
\[
                   \ur(G)\le C\,\frac{\ln d}{d}\,\nu(G).
\]
\end{theorem}

For any integer-valued function $g(d)\ge5$, take the infimum of
$\ur(G)/\nu(G)$ over bipartite graphs with $\nu(G)>0$, girth at least $g(d)$
and maximum degree $d$. Theorems~\ref{th:algo} and~\ref{th:upper} bound this
infimum between $(2-o(1))\ln d/d$ and $(2+\sqrt2+o(1))\ln d/d$.
The same bounds hold with maximum degree \emph{at most} $d$. Indeed, for a
fixed sufficiently large $K$, $(2\ln x-4\ln\ln x-K)/x$ is eventually
decreasing, and the finitely many smaller positive degrees have positive
guarantees by Proposition~\ref{prop:finite}. The upper examples have degree
exactly $d$. Their order may depend on both $d$ and $g$. The leading constant
remains undetermined. Allowing four-cycles would change the question,
since $\ur(K_{d,d})/\nu(K_{d,d})=1/d$.

\subsection{Relation to earlier bounds}\label{sec:prior}

Theorem~\ref{th:cubic} already follows from the visible-rank criterion
of Alrabiah and Guruswami \cite{ag}, the $0.4591$ bi-hole bound of
Axenovich et al.\ \cite[preprint, Corollary~3.2]{assw}, and the count of
regular bipartite graphs of prescribed girth by McKay, Wormald and Wysocka
\cite{mww}. Section~\ref{sec:pairing} gives the deduction in the pairing model.
We also give a self-contained proof using independent permutations and a
degree-preserving switching argument. This proof extends to the grouped
triangular patterns used in Theorem~\ref{th:upper}.

For connected \Cfree{} bipartite graphs of maximum degree at most
$\Delta\ge3$, Baste, Rautenbach and Sau \cite[Theorem~1]{brspre} give a
polynomial-time algorithm with output size at least
\[
 \frac{(\Delta-1)^2+\Delta-2}{(\Delta-1)^3+\Delta-2}\,\ur(G).
\]
At $\Delta=3$ this is $5\ur(G)/9$. Their Theorem~2 gives that same bound
for all connected subcubic bipartite graphs, allowing four-cycles. See also
the journal article on the algorithms \cite{brspub}. For comparison with
$\nu(G)$, their preprint \cite[Lemma~3]{brspre} shows that in a connected
bipartite graph of maximum degree at most $\Delta\ge4$, other than
$K_{\Delta,\Delta}$, every matching can be partitioned into at most
$\Delta-1$ uniquely restricted matchings. In particular,
$\ur(G)\ge\nu(G)/(\Delta-1)$ in that setting.

The order of the lower bound in Theorem~\ref{th:algo} also follows from
earlier tools, even for induced matchings. An induced matching spans only
its own edges. For regular bipartite graphs of girth at least seven,
Alon et al.\ \cite[p.~18, remark after Theorem~4.9]{mult} observed that
every matching contains an induced submatching of relative size
$\Omega(\ln d/d)$. The following argument allows six-cycles and variable
degrees. Form the conflict graph on the edges of a maximum matching,
joining two edges if there is an edge between their endpoints. Its maximum
degree $r$ is at most $2(d-1)$. Any $s\ge1$ vertices correspond to $s$
rows and $s$ columns of the bipartite adjacency matrix. If the row sums
of this submatrix are $a_i$, the absence of four-cycles gives
\[
        \sum_i\binom{a_i}{2}\le\binom{s}{2},
   \qquad \sum_i a_i\le\frac{s}{2}(1+\sqrt{4s-3}),
\]
where the second inequality follows by Cauchy--Schwarz. Each conflict
requires a distinct entry. Thus every neighborhood spans $O(r^{3/2})$
edges. For large $r$, the coloring theorem of Alon, Krivelevich and
Sudakov \cite[Theorem~1.1]{aks} applies with $r^2/f$ as the local edge
bound and $f=c\sqrt r$ for a sufficiently small constant $c>0$. It yields
$O(r/\ln r)$ colors. For bounded $r$ use $r+1$ colors. The largest color
class gives an induced matching of size $\Omega((\ln d)/d)\nu(G)$.

We focus on the explicit coefficient and lower-order term in
Theorem~\ref{th:algo}, together with a deterministic procedure using exact
rational arithmetic. For the upper bound we use the corner count of
Izhakian, Janson and Rhodes \cite{ijr} and the grouping idea from the
zero-forcing witnesses of Kalinowski, Kam\v{c}ev and Sudakov \cite{kks}.
Section~\ref{sec:corner} explains how to count the resulting pattern when
the entries come from permutations.

\section{The cubic counterexample}\label{sec:cubic}

Call the two parts of a bipartite graph its rows and columns. A
\emph{bi-hole of order $t$} consists of $t$ rows and $t$ columns with no
edge between them. It is an all-zero $t\times t$ submatrix. The next
observation is the matching form of the triangular characterization and
zero-rectangle bound of Alrabiah and Guruswami
\cite[Sections 1.5 and 2.3, Lemmas 10 and 11]{ag}. Their zero-rectangle
bound also permits unequal side lengths.

\begin{lemma}\label{lem:order}
A matching in a bipartite graph is uniquely restricted if and only if its
edges can be ordered as $(y_i,x_i)$, with rows $y_i$ and columns $x_i$,
so that $y_ix_j$ is absent whenever $i>j$. Consequently, a uniquely
restricted matching of size at least $2t$ implies a bi-hole of order $t$.
\end{lemma}
\begin{proof}
Draw an arc $i\to j$ when $i\ne j$ and $y_ix_j$ is an edge. A directed
cycle gives another matching covering exactly the same vertices. Conversely,
any other such matching permutes the partners of the rows, and a nontrivial
cycle of that permutation gives a directed cycle. A topological ordering
therefore gives the required order, and such an order rules out directed
cycles. Take the last $t$ rows and the first $t$ columns.
\end{proof}

\subsection{A deduction in the pairing model}\label{sec:pairing}

Here is how the earlier results combine. In the bipartite pairing model
give each of $n$ vertices on each side $d$ labeled half-edges and choose
a uniform bijection between the two sets of $dn$ half-edges. For
$2t\le n$, the probability of a bi-hole of order $t$ is at most
\begin{equation}\label{eq:pairing}
      \binom nt^2\frac{(d(n-t))!^2}{(dn)!\,(d(n-2t))!}.
\end{equation}
Indeed the $dt$ half-edges at a given set of rows must all map outside
the prescribed columns. This is the bound in Axenovich et al.\
\cite[preprint, Lemma~3.4, equation~(7)]{assw}. For $d=3$, let $n$ tend
to infinity through multiples of $10000$ and take $t=4591n/10000$.
The bound tends to zero, as in their derivation of the numerical bound $0.4591$
\cite[preprint, Table~1 and Corollary~3.2]{assw}.

Put $g'=\max\{5,g\}$ and fix an even $h\ge g'$. In the pairing model
with fixed $d\ge3$, the probability of simplicity and girth greater
than $h$ tends to
\[
    \exp\left(-\sum_{j=1}^{h/2}\frac{(d-1)^{2j}}{2j}\right)>0 .
\]
This follows from McKay, Wormald and Wysocka \cite[Corollary~4]{mww}
with $2n$ vertices. Each simple graph on the specified parts is represented
by $(d!)^{2n}$ of the $(dn)!$ pairings. Thus we may require both large
girth and absence of the bi-hole. By Lemma~\ref{lem:order} we obtain
$\ur<2t=0.9182n$. Regularity gives a perfect matching by Hall's theorem.

Both matching numbers are additive over components, since a second
matching covering the same vertices exists precisely when a component
admits such a replacement. For a graph with at least one edge and no isolated vertices, the ratio
is therefore a weighted average of the component ratios, with
weights proportional to their matching numbers. Some component has ratio
at most the average and retains regularity and the girth bound.
This proves Theorem~\ref{th:cubic} from the cited results.

The same reasoning gives the order of the large-degree upper bound.
Indeed, exposing the $dt$ images without replacement bounds
\eqref{eq:pairing} by $\binom nt^2\exp(-dt^2/n)$. For fixed $c>2$ and
$t=\lceil cn\ln d/d\rceil$, the logarithm of this last bound divided by $t$
has limit superior, as $n\to\infty$, at most
$2\ln(ed/(c\ln d))-c\ln d$. This is negative for sufficiently large $d$.
Section~\ref{sec:corner} uses more of the triangular pattern to obtain
the constant in Theorem~\ref{th:upper}.

\subsection{Independent permutations and short cycles}\label{sec:switch}

For a second proof, take the union $P$ of $d$ independent uniform
perfect matchings on parts of size $n$. Each color is a permutation from
columns to rows. We keep parallel copies as distinct colored edges.
The finite distribution differs from that of the pairing model.
We will enforce the girth bound by switching edges within colors.

For a rectangular zero-one matrix $M$, let $\triz(M)$ be the largest $k$
for which there are $k$ distinct rows and $k$ distinct columns, in some
orders, with zeros strictly below the diagonal. The diagonal is unrestricted.
For a bipartite multigraph use its support matrix, with a one for each
adjacent pair. Lemma~\ref{lem:order} gives $\ur(G)\le\triz(G)$ for simple
bipartite $G$, and $\triz\ge2t$ still forces a bi-hole of order $t$.

Adding edges cannot increase $\triz$. Deleting one edge increases it by at
most one. Indeed, if a new pattern uses the newly created zero, remove its
row and the column with the same index in the pattern. The remaining
pattern was valid before the deletion. An edge deletion that leaves the
support unchanged has no cost. These observations apply to $\triz$.
Adding an edge can increase $\ur$ (join two isolated vertices)
or decrease it (close a four-vertex path into a cycle).

\begin{lemma}[Short-cycle repair]\label{lem:repair}
Fix integers $d\ge2$ and $h\ge5$. With probability tending to one as
$n\to\infty$, the union $P$ can be changed into a simple $d$-regular
bipartite graph $G$ of girth at least $h$, preserving a perfect matching
in each color and satisfying
\[
                         \triz(G)\le\triz(P)+2\sqrt n .
\]
\end{lemma}
\begin{proof}
Call a cycle short if it has length less than $h$, counting every pair
of parallel copies as a two-cycle. The expected number of two-cycles
is $\binom d2$, since two specified colors coincide at a given row with
probability $1/n$. For $4\le2j<h$, specify successive vertices of a
cycle and its edge colors in at most $n^{2j}d^{2j}$ ways. A permutation
realizes $a$ prescribed distinct compatible pairs with probability
$1/(n)_a$, where $(n)_a=n(n-1)\cdots(n-a+1)$. Incompatible requirements
have probability zero. Multiplying over colors gives a bound of
$(n-2j+1)^{-2j}$ for each specification. The expected number of short
cycles is $O_{d,h}(1)$. By Markov's inequality there are at most
$\sqrt n$ of them with probability tending to one.

In the current graph choose an edge $uv$ on a short cycle, with $u$ a row.
Choose a same-color edge $u'v'$, with $u'$ a row, lying on no short
cycle and with both ends at distance greater than $h$ from $\{u,v\}$.
At most $h\sqrt n$ edges of the color lie on short cycles. At most
$O_{d,h}(1)$ more meet the distance-$h$ neighborhood of the two ends,
since the degree is bounded. Thus such an edge exists for large $n$.
Replace $uv,u'v'$ by $uv',u'v$ in their color.

A short cycle using exactly one new edge would give an old path between
the two distant regions. This also rules out new parallel pairs. If a
short cycle used both new edges, removing them would leave two old
paths. Either a path joins the two regions, or one path joins $u'$ to
$v'$. In the latter case this path together with the old edge $u'v'$
would have formed a short cycle, contrary to its choice.

Each switch therefore destroys a short cycle and creates none. The
exclusion count remains valid after every switch. At most $\sqrt n$
switches suffice, each removing at most two support entries. Every color
remains a perfect matching, and the final graph has no parallel edges.
The deletion bound for $\triz$ gives the claimed increase of at most
$2\sqrt n$ over all switches.
\end{proof}

\subsection{The strict cubic bound}\label{sec:strict}

\begin{proof}[Permutation proof of Theorem~\ref{th:cubic}]
Set $g'=\max\{5,g\}$ and $d=3$. A fixed set of $t$ columns maps under
one permutation to a uniform $t$-set of rows. For $2t\le n$, the expected
number of bi-holes of order $t$ is therefore
\[
   \binom nt^2\left(\frac{\binom{n-t}{t}}{\binom nt}\right)^3
    =\frac{\binom{n-t}{t}^{3}}{\binom nt}.
\]
For $t=\lceil an\rceil$ and fixed $0<a<1/2$, Stirling's formula gives
the same limiting logarithm per row as \eqref{eq:pairing} at $d=3$.
Writing $H(u)=-u\ln u-(1-u)\ln(1-u)$, this limit is
\begin{align*}
 f(a)&=3(1-a)H\bigl(a/(1-a)\bigr)-H(a)\\
     &=4(1-a)\ln(1-a)-2a\ln a-3(1-2a)\ln(1-2a).
\end{align*}

Take $a=u/m$ with $u=45909$ and $m=100000$ to leave room for the
switches. For $v=m-u$ and $w=m-2u$, the sign is certified by the
integer comparison
\[
        e^{m f(a)}=\frac{v^{4v}}{u^{2u}w^{3w}m^m}<1 .
\]
One can also check the sign using small rational numbers. Write $f(a)$ as
the sum of the logarithms of $2(1-a),2a,16(1-2a),2$ with respective
weights $4(1-a),-2a,-3(1-2a),8-18a$. For each argument $x$ put
$z=(x-1)/(x+1)$. Summing the first seven terms of the logarithm series
with the bound
\[
 \left|\ln x-2\sum_{j=0}^{6}\frac{z^{2j+1}}{2j+1}\right|
       \le\frac{2|z|^{15}}{15(1-z^2)}
\]
gives $-307<10^6 f(a)<-306$.

The expected count tends to zero. Hence with probability tending to one
$\triz(P)<2t$, and we may simultaneously apply Lemma~\ref{lem:repair}
with $h=g'$. The first color still gives $\nu(G)=n$. Since
$0.9182-2a=1/50000$, for all sufficiently large $n$ we have
\[
  \ur(G)\le\triz(G)<2\lceil an\rceil+2\sqrt n
     \le 2an+2+2\sqrt n<0.9182n .
\]
Taking a component of ratio at most the average finishes the proof.
\end{proof}

\section{Selecting private neighbors twice}\label{sec:choice}

Fix a \Cfree{} bipartite graph $G$ of maximum degree $d\ge1$. In the
order of Lemma~\ref{lem:order}, the first column must have no neighbor
among the later rows, and the last row must have no neighbor among the
earlier columns. We first exploit these two conditions separately.

\subsection{Removing low-degree vertices}\label{sec:peel}

Find a maximum matching, keep it as a reference, and restrict to the
subgraph induced by its endpoints. Fix an integer $1\le D\le d$.
Use the following rules with degrees taken in the current graph.
\begin{itemize}
\item If a column $x$ has degree less than $D$, reserve its reference
edge for the first position. Delete the reference pairs containing the
neighbors of $x$ and recurse. Every remaining row misses $x$.
\item If a row $y$ has degree less than $D$, reserve its reference
edge for the last position. Delete the reference pairs containing the
neighbors of $y$ and recurse. Every remaining column misses $y$.
\end{itemize}
Each deletion removes both endpoints of every affected pair, including
the reserved pair. The current graph is always induced on complete
reference pairs, so it has no isolated vertices. Each step reserves one
edge and removes at least one and at most $D$ pairs. If $k$ edges have
been reserved and $n$ pairs remain when neither rule applies, then
\begin{equation}\label{eq:peel}
                      \nu(G)\le Dk+n .
\end{equation}
An ordered matching on the remaining graph extends to one in $G$ by
putting the first-position edges before it in order of removal and the
last-position edges after it in reverse order. This works even if $n=0$.

We call the remaining graph the \emph{core}. Assume henceforth that
$n>0$. Its column set $\X$ and row set $\Y$ have size $n$ each. All
neighborhoods in this section are taken in the core, where
$D\le d_v=|N(v)|\le d$. We are free to use edges outside the reference
matching.

\subsection{Two induced matchings in the core}

Choose a rational $0<p<1$ such that $Q<1$, where
\[
          a=(1-p)^{d-1},\qquad Q=\frac p a,\qquad
          q_y=\frac{p}{(1-p)^{d_y-1}}\quad(y\in\Y).
\]
In particular $q_y\le Q$ for every row. The two choices are as follows.
\begin{enumerate}
\item Include each column in $X$ independently with probability $p$.
For each $x\in X$ with a \emph{private row}, that is, a row $y$ with
$N(y)\cap X=\{x\}$, take one such edge $yx$. Let $F(X)$ count these edges.
\item Put $U_y=\ind\{N(y)\cap X=\varnothing\}$. Give each row $y$ a
fresh independent coin of success probability $q_y$, independent of $X$.
Include $y$ in $Y$ if $U_y=1$ and its coin succeeds. For each $y\in Y$
with a private column $x$, meaning $N(x)\cap Y=\{y\}$, take one such
edge $yx$.
\end{enumerate}

Each step gives an induced matching. The eligibility test $U_y=1$
uses all of $X$, including columns that failed to find a private row.
A second-step row therefore misses all first-step columns, and none of
its neighbors belongs to $X$. In particular, the two matchings have
disjoint endpoints. Ordering first-step edges before second-step edges
gives a submatrix of the form
\[
                     \begin{pmatrix} I & * \\ 0 & I\end{pmatrix}.
\]
The zero block gives the order in Lemma~\ref{lem:order}. The decomposition
into two induced matchings applies to the core output. Restoring the
reserved edges preserves the order, which is all we need.

Conditional on $x\in X$, each $y\in N(x)$ is private with probability
$(1-p)^{d_y-1}\ge a$. The sets $N(y)\setminus\{x\}$ for these rows are
pairwise disjoint by the absence of four-cycles. Thus the conditional
failure probability for $x$ is at most $(1-a)^D$, and
\begin{equation}\label{eq:phase1}
                  \E F(X)\ge np[1-(1-a)^D].
\end{equation}
The choice of $q_y$ compensates for the varying row degrees. Indeed,
$\Pp(y\in Y)=(1-p)^{d_y}q_y=p(1-p)$ for every $y$.
It remains to control the chance that a selected row has no private column.

\subsection{Six-cycles and a reciprocal moment}\label{sec:moment}

Take the three rows of a six-cycle with neighborhoods
$\{0,1\},\{1,2\},\{0,2\}$, and put $p=1/4$. Given that the first row is
in $Y$, columns $0$ and $1$ are outside $X$. The other two rows are both
eligible exactly when column $2$ is outside $X$. Their independent row
coins each succeed with probability $1/3$. The first row fails to have a
private column precisely when both other rows are selected. This has
conditional probability $(3/4)(1/3)^2=1/12$, whereas the product of the
two conditional marginal probabilities is $1/16$.

To handle this dependence we first fix $X$. For $x\in N(y)$ put
\[
         A_{xy}=A_{xy}(X)=
              \prod_{z\in N(x)\setminus\{y\}}(1-q_z U_z).
\]
This number is positive. Given $X$ with $U_y=1$ and given $y\in Y$,
it is the probability that $x$ is private to $y$. We bound the joint
failure probability by a sum before averaging over $X$.

\begin{lemma}\label{lem:recip}
Write $s=d_y$ and $c_s=s^s/(s+1)^{s+1}$. For each $X$ with $U_y=1$,
\begin{align}
 \Pp(y\text{ has no private column}\mid X,y\in Y)
   &=\prod_{x\in N(y)}(1-A_{xy}) \notag\\
   &\le \frac1s\sum_{x\in N(y)}(1-A_{xy})^s
    \le \frac{c_s}{s}\sum_{x\in N(y)} A_{xy}^{-1}.
       \label{eq:arithmetic}
\end{align}
Moreover, for each $x\in N(y)$,
\begin{equation}\label{eq:inverse}
 \E[A_{xy}^{-1}\mid y\in Y]
    =\prod_{z\in N(x)\setminus\{y\}}\left(1+\frac{p}{1-q_z}\right)
    \le \left(1+\frac{p}{1-Q}\right)^{d-1}.
\end{equation}
\end{lemma}

\begin{proof}
For fixed $X$, distinct columns $x\in N(y)$ use disjoint sets of other
row coins, since two such columns sharing a second row would give a
four-cycle. This gives the product. Apply the arithmetic--geometric
mean inequality to the $s$ terms $(1-A_{xy})^s$, and then use
$\max_{0\le u\le1}u(1-u)^s=c_s$.

Now condition only on $y\in Y$. This fixes all columns of $N(y)$
outside $X$ and the row coin at $y$ to success. Fix \emph{one}
$x\in N(y)$. The sets $N(z)\setminus\{x\}$ for
$z\in N(x)\setminus\{y\}$ are pairwise disjoint and disjoint from
$N(y)$. Either type of intersection would give a four-cycle through $x$.
The indicators $U_z$ for this one column are thus conditionally
independent with means $(1-p)^{d_z-1}$. For each factor,
\[
 \E[(1-q_zU_z)^{-1}\mid y\in Y]
     =1+(1-p)^{d_z-1}\frac{q_z}{1-q_z}
     =1+\frac{p}{1-q_z}.
\]
Multiplication proves \eqref{eq:inverse}. We need no independence between
the terms for distinct $x$ when averaging the sum in \eqref{eq:arithmetic}.
\end{proof}

\section{A deterministic algorithm}\label{sec:algorithm}

We use the two inequalities in \eqref{eq:arithmetic} for different
purposes. The reciprocal moment gives a uniform lower bound. The
intermediate sum of powers gives a score whose conditional expectation
can be computed exactly after any partial choice of columns.

\begin{proposition}\label{prop:finite}
Let $G$ be a \Cfree{} bipartite graph of maximum degree $d\ge1$.
Take an integer $1\le D\le d$ and a rational $0<p<1$ with
$Q=p/(1-p)^{d-1}<1$. With $a=(1-p)^{d-1}$ and
$c_D=D^D/(D+1)^{D+1}$, set
\begin{equation}\label{eq:finite}
 R=p[1-(1-a)^D]+p(1-p)
       \max\left\{0,1-c_D\left(1+\frac{p}{1-Q}\right)^{d-1}\right\}.
\end{equation}
There is a deterministic algorithm returning a uniquely restricted matching
of size at least $\min\{1/D,R\}\nu(G)$. Its running time is polynomial
in the size of the explicitly given graph and in the bit length of $p$.
\end{proposition}

\begin{proof}
Apply the reduction of Section~\ref{sec:peel}. We first show how to get
at least $nR$ edges on a nonempty core.

\smallskip\noindent\emph{A score for the first choice.}
Let $Z$ be the number of edges obtained by both steps on the core.
For fixed $X$, the first inequality of \eqref{eq:arithmetic} gives
$\E[Z\mid X]\ge S(X)$, where
\begin{equation}\label{eq:power}
 S(X)= F(X)+\sum_{y\in\Y}\frac{q_yU_y}{d_y}
       \sum_{x\in N(y)}\left[1-(1-A_{xy})^{d_y}\right].
\end{equation}
An ineligible row contributes zero. This score is at least $F(X)$.
It also dominates the expression with each bracket replaced by
$1-c_{d_y}/A_{xy}$. For any function $W$ of $X$,
\[
       \E[q_yU_y W(X)]=p(1-p)\E[W(X)\mid y\in Y].
\]
Since $c_s=\max_{0\le u\le1}u(1-u)^s$ is nonincreasing in $s$, the
expected contribution of each row to $S-F$ is at least
\[
             p(1-p)\left[1-c_D\left(1+\frac{p}{1-Q}\right)^{d-1}\right]
\]
by \eqref{eq:inverse}. Taking the larger of this bound and zero, and
using \eqref{eq:phase1}, gives $\E S\ge nR$.

\smallskip\noindent\emph{Computing conditional expectations.}
Fix any partial assignment of the column decisions. Write $p_u=0$ or
$1$ for a fixed column, and $p_u=p$ for an undecided column. All
expectations in this step are conditional on that assignment. The
quantities $q_y$ keep their original values. Disjointness of the column
sets used in \eqref{eq:phase1} gives the exact expectation of $F$ as
\begin{equation}\label{eq:first}
 \sum_{x\in\X}p_x
   \left[1-\prod_{y\in N(x)}
   \left(1-\prod_{u\in N(y)\setminus\{x\}}(1-p_u)\right)\right].
\end{equation}
For the remaining terms in \eqref{eq:power}, compute
$P_y=\prod_{u\in N(y)}(1-p_u)$. If $P_y=0$, skip the row. Otherwise
multiply its conditional contribution given $U_y=1$ by $P_y$.
For fixed $x\in N(y)$ and $1\le j\le d_y$, the same disjoint sets as
in the proof of \eqref{eq:inverse} give
\begin{equation}\label{eq:powers}
 \E[A_{xy}^j\mid U_y=1]
 =\prod_{z\in N(x)\setminus\{y\}}
 \left(1-\big[1-(1-q_z)^j\big]
             \prod_{u\in N(z)\setminus\{x\}}(1-p_u)\right).
\end{equation}
Indeed, when $U_y=1$, column $x$ is absent. The inner product is then
the probability of $U_z=1$. The factor in parentheses averages
$(1-q_z U_z)^j$. Summing \eqref{eq:powers} with coefficients
$(-1)^{j+1}\binom{d_y}{j}$ evaluates the required bracket. Keeping all
these moments avoids replacing a random product by its mean before
taking powers.

\smallskip\noindent\emph{Fixing the choices.}
For each undecided column choose a value maximizing the next conditional
expectation of $S$. Throughout, consider only branches of positive
conditional probability. The current value is a convex combination of
the available successor values, so the final $X$ satisfies $S(X)\ge nR$.
At this point pass to $\E[Z\mid X]$, which is at least $S(X)$.
Fix every row with $U_y=0$ to zero. The remaining row coins are
independent with probabilities $q_y$. The expected number of second-step
edges is given by \eqref{eq:first} with rows and columns interchanged,
using probabilities $0$ or $1$ for fixed rows and $q_y$ for undecided
rows. Fix these decisions one at a time to preserve or increase the
expected output. For both passes ties may be resolved in favor of
exclusion. Selecting any available private witnesses now yields the
required core matching.

After restoring the reserved edges, Lemma~\ref{lem:order} and
\eqref{eq:peel} give a uniquely restricted matching of size at least
\[
         k+nR\ \ge\ \min\{1/D,R\}(Dk+n)
                       \ \ge\ \min\{1/D,R\}\nu(G).
\]
If the core was empty, the same calculation applies with $n=0$.

\smallskip\noindent\emph{Bit complexity.}
Let $N=|V(G)|$ and let $B_p$ be the bit length of $p$. Maximum matching
by augmenting paths, the reduction and the recovery of witnesses all take
polynomial time. We have $d<N$. Each precomputed $q_y$ has
$O(d(B_p+1))$ bits, and each binomial coefficient has $O(d)$ bits.
A direct evaluation of the score has at most $nd$ incidences, at most $d$
powers per incidence and at most $d$ factors per power. Each factor uses
$O(d)$ operations when powers are written as products. Thus even an
expression tree with precomputed probabilities as leaves uses
$O(nd^4)$ operations per evaluation.

For addition, subtraction and multiplication of rationals, the bit
length of the numerator or denominator before reduction is bounded by
the sum of the two operand bit lengths plus a constant. Induction on
the tree therefore bounds intermediate bit lengths by
$O(nd^4[d(B_p+1)+\log(N+1)])$. Exact comparisons also have polynomial
bit cost. There are at most $2n$ decisions in the core. Recomputing
each conditional expectation from the current decisions suffices.
\end{proof}

\subsection{Choosing the parameters}\label{sec:parameters}

\begin{proof}[Proof of Theorem~\ref{th:algo}]
If the graph has no edges, return the empty matching. Otherwise let
$H_j=\sum_{i=1}^j 1/i$ and choose
\[
 D=\max\left\{1,\left\lfloor\frac{d}{2H_d}\right\rfloor\right\},
 \qquad p=\max\left\{\frac{1}{3d},
                    \frac{H_d-2H_{\lceil H_d\rceil}}{d}\right\}.
\]
While $p\ge(1-p)^{d-1}$, halve $p$. The starting value lies in $(0,1)$
and $1\le D\le d$. Once $p\le1/(3d)$, Bernoulli's inequality gives
$(1-p)^{d-1}\ge1-(d-1)p>2/3$. Hence $O(\log(d+1))$ halvings suffice.
The harmonic numbers can be computed with common denominator $d!$
since $\lceil H_d\rceil\le d$. Their bit lengths are $O(d\log(d+1))$.
All choices are effective, including the tests at small degrees.

Put $L=\ln d$. For large $d$, before any halving,
$dp=L-2\ln L+O(1)$ and $D\sim d/(2L)$. Since $dp^2=o(1)$, we have
\[
 \ln a=-(d-1)p+O(dp^2)=-L+2\ln L+O(1),\qquad
 a=\Theta(L^2/d).
\]
Thus $Q=p/a=O(1/L)$, so no halving occurs for large $d$. Now
$(1-a)^D\le e^{-Da}=e^{-\Omega(L)}$ and
$dp/(1-Q)=L-2\ln L+O(1)$. Using $c_D\le1/D$ gives
\[
 c_D\left(1+\frac{p}{1-Q}\right)^{d-1}
   \le D^{-1}\exp\left(\frac{dp}{1-Q}\right)=O(1/L).
\]
In \eqref{eq:finite} the loss from $2p$ is at most
$pe^{-\Omega(L)}+p^2+O(p/L)=O(1/d)$. Also $1/D\ge 2H_d/d\ge2L/d$
for large $d$. The result follows from Proposition~\ref{prop:finite}.
\end{proof}

\section{Regular graphs at large degree}\label{sec:corner}

Splitting an ordered pattern in half uses a single empty rectangle.
To retain more of its zeros we take a larger corner and group consecutive
indices. For independent random entries, Izhakian, Janson and Rhodes
\cite[preprint, Definition~2.1 and equation~(2.2)]{ijr} count the same
corner, up to transposition. Their $\nu_0(L,J)$ is the number $B$ below.
The grouping of witnesses and the constant $2+\sqrt2$ also occur in
the analysis of zero forcing in $G_{n,p}$ by Kalinowski, Kam\v{c}ev
and Sudakov \cite[Section~3, Lemma~3.2]{kks}. Here each permutation
samples without replacement. The nesting of the forbidden row sets
allows us to bound its probability of avoiding the whole corner.

\begin{lemma}\label{lem:corner}
Let $L,J,b$ be positive integers with $J\le L$, $2J\ge L$ and $Lb\le n$.
Let $P$ be the union of $d$ independent uniform perfect matchings on
parts of size $n$. Put
\[
                  B=J^2-\frac{(2J-L)(2J-L+1)}{2}.
\]
Then
\[
 \Pp\{\triz(P)\ge Lb\}
       \le \left(\frac{en}{b}\right)^{2Jb}
                      \exp\left(-\frac{dBb^2}{n}\right).
\]
\end{lemma}
\begin{proof}
Take a pattern of order $Lb$ and split its rows and columns, in order,
into $L$ groups of size $b$ on each side. Keep the last $J$ row groups
and the first $J$ column groups, with their original indices. A row group
$i$ and column group $j$ must form an empty block if $i>j$. Discard all
other constraints. Column group $j$ has $r_j=\min\{J,L-j\}$ forbidden
row groups. The complementary triangle of blocks has size
$(2J-L)(2J-L+1)/2$, so $\sum_{j=1}^J r_j=B$.

Fix ordered lists of groups, disjoint on each side. The number of such
choices is at most $\binom nb^{2J}$ since the order within groups does
not matter. For one permutation expose the images of columns in order
of their groups. At any step in group $j$, all $r_j b$ forbidden rows
remain unoccupied if the previous steps succeeded. Every earlier column
had to avoid a superset of these rows. Given a successful history of
positive probability with $k$ images exposed, the next success probability
is therefore
\[
                       1-\frac{r_j b}{n-k}\le1-\frac{r_j b}{n}.
\]
The probability for one permutation is at most
$\prod_{j=1}^J(1-r_j b/n)^b\le\exp(-Bb^2/n)$. Independence across
permutations, a union bound over the group choices and
$\binom nb\le(en/b)^b$ prove the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Use the girth threshold $g'=\max\{5,g\}$. Fix $2+\sqrt2<C'<C$.
For increasing $L$, take $J$ a nearest integer to $L/\sqrt2$.
Writing $x=1/\sqrt2$, we have
\[
        \frac{B}{L^2}\longrightarrow x^2-\frac{(2x-1)^2}{2}
                  =\sqrt2-1,\qquad
        \frac{2JL}{B}\longrightarrow 2+\sqrt2 .
\]
Fix $L,J$ with $2JL/B<C'$. For $d$ large enough that $C'\ln d/d<1$,
put $b=\lfloor C'n\ln d/(Ld)\rfloor$. For fixed $d$ and large $n$
we have $b\ge1$ and $Lb\le n$. As $n\to\infty$, the logarithm of the
bound in Lemma~\ref{lem:corner}, divided by $b$, tends to
\[
       \left(2J-\frac{BC'}{L}\right)\ln d
          -2J\ln\ln d +2J\ln(eL/C').
\]
The coefficient of $\ln d$ is negative. Hence there is a threshold
$d_0(C)$, independent of $g$, for which the limit is negative whenever
$d\ge d_0(C)$.
For every such fixed $d$ and every fixed $g$, the event $\triz(P)<Lb$
and the repair event of Lemma~\ref{lem:repair} with $h=g'$ hold
simultaneously with probability tending to one.

Choose $n$ large enough also to have
$2/\sqrt n\le(C-C')\ln d/d$. The repaired graph satisfies
\[
    \ur(G)\le\triz(G)<Lb+2\sqrt n\le C\,\frac{\ln d}{d}\,n.
\]
A color class gives a perfect matching, so $\nu(G)=n$. A component of
ratio at most the average has all the required properties.
\end{proof}

\section*{Use of artificial intelligence}
Generative AI tools, including OpenAI Codex, were used to develop and
check mathematical arguments about the probabilistic bounds and the
deterministic algorithm. They also assisted with literature searches,
source comparisons, writing and running verification code, and drafting
and revising the English text and \LaTeX{} source. The proofs do not rely
on the finite experiments.

\end{document}